\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A linear error term for asymmetric extremal numbers of even subdivisions},
 pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},
 pdfkeywords={even subdivisions, asymmetric extremal numbers, branching random walks}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Inc}{\operatorname{Inc}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\title{\bfseries A linear error term for asymmetric extremal numbers of even subdivisions}
\author{Bernardo Quintero\\[-1pt]
\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{December 2026}
\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Jiang and Longbrake asked whether the logarithm in the error term of
their bounds for even subdivisions can be removed. We prove that it
can, both for subdivisions of multigraphs and for the sharper bound
for simple subdivisions of complete bipartite graphs. A branching
random walk gives compatible weights to a tree and all its subtrees.
This lets us discard paths with too few extensions without passing to
an almost biregular subgraph. We extend the sharper bound to even
subdivisions of incidence graphs of $s$-uniform, $s$-partite
hypergraphs with a common vertex. For paths of length two the
partition assumption can be dropped.
\end{abstract}

\section{Introduction}

How many edges force a subdivision when the two sides of the host
graph can have very different sizes? For positive integers $m\le n$, write $\ex(m,n,H)$
for the maximum number of edges in a bipartite graph with parts of
sizes $m,n$ that contains no copy of $H$. We allow either orientation
of the bipartition in each connected component. All graphs are finite. Host graphs
are simple and the multigraphs we subdivide are loopless. Every
forbidden pattern, including a hypergraph, has at least one edge.

Write $F^{(L)}$ for the graph obtained by replacing every edge of $F$
by a path of length $L$. All internal vertices are new and distinct,
including those on paths replacing parallel edges. Throughout,
$L=2k$ for an integer $k\ge1$. Constants in the bounds may depend on $L$ and
the fixed graph or hypergraph being subdivided.

\begin{theorem}\label{thm:multi}
For every fixed multigraph $F$,
\[
 \ex(m,n,F^{(L)})=O\bigl(m^{1/2+1/L}\sqrt n+n\bigr).
\]
\end{theorem}

\begin{theorem}\label{thm:simple}
For $2\le s\le t$,
\[
 \ex(m,n,K_{s,t}^{(L)})=
 O\bigl(m^{1/2+(1-1/s)/L}\sqrt n+n\bigr).
\]
\end{theorem}

Janzer proved the corresponding bounds in an unrestricted host
\cite[Theorem~1.6]{Jlong}, \cite[Theorem~1.4]{Jbip}. In the first
reference the subdivision parameter counts internal vertices.
Jiang and Longbrake \cite[Theorems~1.6 and~1.7]{JL} obtained both
asymmetric bounds with $n\log m$ in place of $n$. They asked in
Section~6.1 whether $O(n)$ suffices. Theorems~\ref{thm:multi}
and~\ref{thm:simple} answer this question. A multigraph on $p$
vertices of maximum edge multiplicity $r$ is contained in the
complete multigraph with $r$ edges on each pair. Thus
Theorem~\ref{thm:multi} includes both of their bounds for multiple
paths. The case $s=1$ of the simple bound follows from the elementary
linear bound for a fixed tree.

The improvement matters near the point where the bound becomes
linear. For instance, Theorem~\ref{thm:simple} gives $O(n)$ edges
once $n\ge m^{1+(1-1/s)/k}$.

For $L=2$, K\"odm\"on, Li and
Zeng \cite[Theorem~1.1]{KLZ} proved the threshold bound $2-1/s$
even when the branch vertices must lie on the $m$-side. They
showed that no smaller exponent works for all $t$. Jiang and
Longbrake \cite[Section~6.1, p.~27]{JL} observed that the same
method with their Proposition~6.1 gives Theorem~\ref{thm:simple}
for $L=2$ throughout the range $m\le n$.

Theorem~\ref{thm:multi} for $L=2$ follows from the classical
pair count. Indeed, join pairs on the $m$-side with at least
$|E(F)|$ common neighbours. This graph has no clique of order
$|V(F)|$, since we could choose distinct subdivision vertices
greedily. By Tur\'an's theorem each neighbourhood of size $D$
on the $m$-side contains at least $c_F D^2-O(D)$ missing pairs
for a constant $c_F>0$. Each such pair is counted fewer than
$|E(F)|$ times. Summing and using Cauchy--Schwarz gives
$O(m\sqrt n+n)$ edges. Thus the new range of the two error-term
bounds is $L\ge4$.

For any fixed forbidden graph
containing a cycle, a star with $n$ edges shows why a linear term
is needed.

We use the same proof to treat a larger class of patterns. For an
$s$-uniform hypergraph $\mathcal H$ with possible repeated edges, its
incidence graph has one vertex for each point and one for each edge
occurrence. Adjacency means containment. We call a point belonging to
every edge an \emph{apex}.

\begin{theorem}\label{thm:inc}
Let $\mathcal H$ be a fixed $s$-uniform hypergraph with an apex,
where $s\ge2$. Suppose that its points can be partitioned into $s$
classes, each edge meeting each class once. Then
\[
 \ex\bigl(m,n,\Inc(\mathcal H)^{(L)}\bigr)
 =O\bigl(m^{1/2+(1-1/s)/L}\sqrt n+n\bigr).
\]
For $L=2$ the partition hypothesis may be dropped.
\end{theorem}

Taking $t$ copies of the same $s$-set gives
Theorem~\ref{thm:simple}. For $L=2$ another example is obtained by
adding one common point to every edge of an arbitrary graph, such
as a triangle.

The obstacle in counting paths is that a high-degree internal vertex
can occur in many more paths than a low-degree vertex. We give each
internal vertex a compensating weight. Section~\ref{sec:station}
shows that the weights are compatible with every connected restriction
and adapts the robust families of Jiang and Longbrake to this setting.
Section~\ref{sec:paths} converts such families into disjoint paths
of the required length. Section~\ref{sec:multi} proves
Theorem~\ref{thm:multi} by joining two walks at their midpoint.
Sections~\ref{sec:bip} and~\ref{sec:spider} use several walks from
one point to prove Theorem~\ref{thm:inc}.

\section{Counting trees in an irregular graph}\label{sec:station}

Let $G_0$ have parts $M,N$ of sizes $m,n$ and $E_0$ edges. We may
assume $E_0>0$. Set
\[
 a=\frac{E_0}{4m},\qquad b=\frac{E_0}{4n},\qquad d=b.
\]
Repeatedly remove vertices of current degree below $a$ in $M$ or
below $b$ in $N$. The remaining graph $G$ has $E>E_0/2$ edges,
since fewer than $ma+nb$ edges are lost.
Use the same names for its two parts. We can take $d$ larger than
any constant depending only on the forbidden graph, since otherwise
$E_0=O(n)$. Write $D(v)$ for the degree in $G$ and set
\[
 \rho(v)=\begin{cases} a/D(v)&v\in M,\\ b/D(v)&v\in N.\end{cases}
\]
Thus $a\ge b=d$, $d\le m/4$, $D(v)\ge d$ and $0<\rho(v)\le1$.
All these quantities stay fixed during the proof.

\subsection{One measure for all the subtrees}

Consider a labelled tree $T$ with a specified assignment of its two
sides to $M,N$. Write $T_M,T_N$ for the corresponding sets of
vertices. Give a homomorphism $\phi:T\to G$ respecting this assignment
weight
\begin{equation}\label{eq:weight}
 w_T(\phi)=\prod_{u\in V(T)}\rho(\phi(u))^{\deg_T(u)-1},
 \qquad Z_T=E a^{|T_N|-1}b^{|T_M|-1}.
\end{equation}
Use $w_T$ also for the sum of weights of a family. By a \emph{copy}
we mean an injective homomorphism with the prescribed assignment.

Choose a root of $T$ and send it to $v$ on its prescribed side with
probability $D(v)/E$. Independently at each step send a child to a
uniformly chosen neighbour of its parent. This is the branching random
walk used in \cite[Section~2]{CKLL}. The probability of $\phi$ is
\[
 \frac1E\prod_{u\in V(T)}D(\phi(u))^{1-\deg_T(u)}
 =\frac{w_T(\phi)}{Z_T}.
\]
In particular $Z_T$ is the total weight of all homomorphisms. The
formula also holds for a single vertex. For instance, on the $M$
side the weight is $\rho(v)^{-1}$ and the normalizing factor is $E/a$.

The distribution is independent of the root. Rooting in any nonempty
connected subtree $S$ and generating $S$ first shows that the
restriction has exactly the distribution for $S$. Thus discarding
all copies of $T$ whose restriction belongs to a family $\mathcal B$
on $S$ costs a fraction at most
\begin{equation}\label{eq:proj}
                       w_S(\mathcal B)/Z_S
\end{equation}
of the total weight $Z_T$. At each step the chance of hitting any
specified earlier vertex is at most $1/d$, so a random map is a copy
with probability $1-O_T(1/d)$.

\subsection{From weight to disjoint copies}

We adapt the robust families in \cite[Definitions~3.1 and~3.5,
Lemmas~3.4 and~3.6]{JL}. Fix a sufficiently large integer $\eta$.
For an $h$-edge tree, $h\ge1$, set $H_h=\eta^{h^2}$. In a family of
copies, partition the maps according to the images of all the labelled
leaves. A class of weight at least $H_h$ is \emph{heavy}, and the
others are \emph{light}. When restricting a family to a subtree, count
each distinct restriction once and use the subtree's own weight.

Splitting $T$ at a nonleaf $u$ gives one tree per component of $T-u$,
each with $u$ and the incident edge restored. Call a family
\emph{admissible} if, after every such split, the restriction to each
piece has only light classes.

A family is \emph{robust} if it has the following properties.
\begin{enumerate}
\item Every leaf vector occurring in it occurs on $\eta$ copies
      disjoint outside their common leaves.
\item Whenever $S\subset S'$ are nonempty connected subtrees
      differing by one vertex, every occurring restriction to $S$
      has at least $\eta$ distinct extensions to $S'$ in the family.
\end{enumerate}
The second property allows us to grow any occurring subtree, one
vertex at a time, avoiding a bounded set of vertices.

\begin{lemma}\label{lem:robust}
Let $T$ have $h\ge2$ edges. An admissible family whose classes are
all heavy contains a robust subfamily after deletion of weight at most
$2c_T\eta Z_T/d$, where $c_T$ is the number of subtree pairs in the
second property.
\end{lemma}

\begin{proof}
Whenever the second property fails, take a witnessing restriction on
$S$ and delete all remaining copies with that restriction. For a fixed
pair $S,S'$ each restriction is used at most once. Conditional on the
restriction, the new image is uniform on at least $d$ neighbours. The
deleted copies use fewer than $\eta$ of these. Summing over
restrictions, the total loss for this pair is at most $\eta Z_T/d$.

Interleave these operations with deleting any remaining class of
weight below $H_h/2$. Each such deletion costs at most what the
extension deletions have already removed from the same class. This
proves the asserted bound on total loss. The procedure terminates
since each operation removes at least one copy.

To see why the surviving classes supply disjoint copies, fix a leaf
vector. If a maximal collection of copies disjoint off the leaves
has fewer than $\eta$ members, their internal vertices form a set
$W$ of size less than $\eta h$ meeting the interior of every copy
in the class. Fix the image $v\in W$ of a nonleaf $u$. For the
pieces $T_1,\ldots,T_j$ obtained by splitting at $u$, we have
\begin{equation}\label{eq:split}
 w_T(\phi)=\rho(v)^{j-1}\prod_{i=1}^j w_{T_i}(\phi|_{T_i})
 \le\prod_{i=1}^j w_{T_i}(\phi|_{T_i}).
\end{equation}
Each piece now has all its leaf images fixed. Its class is light by
admissibility. Summing over all tuples of restrictions, even those
that cannot occur together, bounds the weight by
$\prod_i H_{e(T_i)}$. Since the positive edge counts sum to $h$ and
$j\ge2$, their squares sum to at most $(h-1)^2+1$. Summing over $u,v$
bounds the entire class by
\[
 \eta h^2 \eta^{(h-1)^2+1}< H_h/2
\]
for sufficiently large $\eta$. This contradicts survival.
\end{proof}

\subsection{Moving a leaf}

We record the elementary operation behind the linkage arguments of
\cite[Lemmas~3.7--3.9]{JL}. Given an occurring leaf vector of a
robust family on a tree with at least two edges, one can move any
one leaf along a fresh path of any prescribed bounded even length.
The other leaf images stay fixed and the new leaf vector still occurs.

Let $x$ be the current leaf image. Include $x$ and every vertex
already used on the moving path in a forbidden set of fewer than
$\eta$ vertices. The first robustness property gives a copy with this
leaf vector whose interior misses the set. In particular the
neighbour $z$ of $x$ is fresh. Fix the whole tree except the leaf.
The second property gives at least $\eta$ choices for its new
image $x'$, so some choice lies outside the forbidden set. The
step $xzx'$ extends the path, and we update the set before repeating.
Only the successive steps, and the final leaf vector, need be
kept. In all applications the forbidden set has size bounded in
terms of the target graph and $L$. We choose $\eta$ larger than
these bounds before choosing the minimum degree threshold.

\section{Paths and their endpoints}\label{sec:paths}

From here on $h$ counts paths or spiders, independently of the
subscripts of $H_j$. Fix an integer $h$ larger than the order of
the subdivision we want to embed. Let $R$ be the graph on $V(G)$ joining distinct vertices
that have $h$ internally disjoint paths of length $L$ between them.
Any prescribed bounded enlargement of $h$ is allowed. Call the
endpoints of an edge of $R$ \emph{linked}.

\begin{lemma}\label{lem:stretch}
Suppose that a copy in a robust family of $j$-edge paths contains a
segment of length $2l$, where
\[
        2\le j\le 2k,\qquad
        \max(1,j-k)\le l\le\lfloor j/2\rfloor .
\]
The endpoints of the segment are linked.
\end{lemma}

\begin{proof}
Let the segment run from $u$ to $v$. We will find a path of length
$2k$ from $u$ to $v$ avoiding a prescribed bounded set $W$ disjoint
from $\{u,v\}$. Keep the segment fixed and extend it on both sides
within the family. By the second robustness property we can choose
the new vertices outside $W$. This gives two paths from $u,v$ to
the leaves $x,y$ with total length $j-2l$. Either may have length
zero.

Move $x$ while fixing $y$ by the operation above, using a path of
length $2(k-j+l)$ to a new leaf $x'$. This length is nonnegative,
and for length zero take $x'=x$. Avoid $W$ and the two paths just
chosen except for the attachment at $x$. Now choose a member of the
family with leaves $x',y$ whose interior avoids all these paths,
$u,v$ and $W$. The resulting route has length
\[
                 (j-2l)+2(k-j+l)+j=2k.
\]
Its pieces meet only at their attachments. The interior of the
initial segment was never required in the route, so $W$ was free to
meet it. Repeating with earlier interiors added to $W$ gives the
$h$ required paths.
\end{proof}

\subsection{The path families}

For both starting sides define retained paths recursively, starting
with all one-edge paths. For $2\le j\le L$ consider the copies of the
$j$-edge path all of whose proper subpaths are retained. Here a
subpath has at least one edge. Remove all heavy endpoint classes
from this family and retain the rest. The definitions are unchanged
by reversing the path.

Let $\mathcal B_j$ be the removed family, with the starting side
understood. It is admissible, since both pieces of any split are
retained shorter paths. By Lemma~\ref{lem:robust} there is a robust
subfamily $\mathcal B'_j$ with
\begin{equation}\label{eq:discard}
 \Prb(\text{a stationary $j$-edge walk belongs to }
               \mathcal B_j\setminus\mathcal B'_j)
 = O(1/d).
\end{equation}
A path that is not retained contains a member of some $\mathcal B_j$,
as is seen by choosing a shortest unretained subpath. Thus in any
fixed tree we can avoid all the losses in~\eqref{eq:discard} at
total probability cost $O(1/d)$, by~\eqref{eq:proj}. The task is to
avoid the robust families themselves.

\section{Subdivisions of multigraphs}\label{sec:multi}

\begin{proof}[Proof of Theorem~\ref{thm:multi}]
We may take $F$ to have $p\ge2$ vertices and $r\ge1$ edges on each
pair. Suppose that $G$ contains no $F^{(L)}$. Then $R$ contains no
$K_p$. Otherwise, using the clique vertices as branch vertices,
choose the $r$ paths for each pair in turn, avoiding the remaining
branch vertices and all earlier interiors. Each forbidden vertex
rules out at most one of the $h$ candidate paths.

We will find a positive fraction of stationary $L$-edge walks
starting in $M$ that are retained paths. First we arrange that within
each half of the walk the endpoints of every two-edge segment are
unlinked. Then we join the two halves so that the vertices at every
equal distance from the midpoint are also unlinked.

\paragraph{Choosing one half.}
Take $\varepsilon=1/(16(p-1))$. Temporarily delete an edge $ux$ if
among the current neighbours of $u$ there are fewer than
$\varepsilon D(u)$ vertices $y\ne x$ with $xy\notin E(R)$.
Use either endpoint that allows the deletion, and charge it to that
endpoint. The degree $D(u)$ always refers to $G$. Continue
until no deletion is possible. For each remaining edge $ux$,
at least $\varepsilon D(u)$ remaining neighbours $y\ne x$ of $u$
then satisfy $xy\notin E(R)$.

If $q$ deletions are charged to $u$, list the corresponding neighbours
in deletion order. Each has fewer than $\varepsilon D(u)$ later
nonneighbours in $R$, since all later vertices were available at
its deletion. By Tur\'an's theorem the number of missing edges of
$R$ on this list is at least $q^2/(2(p-1))-q/2$. Hence
\[
              q\le 2(p-1)\varepsilon D(u)+p-1.
\]
Summing over $u$ and using $D(u)\ge d$ shows that at least half the
edges remain for large $d$.

Call a $k$-edge walk acceptable if it is simple, uses only remaining
edges and has unlinked endpoints on every two-edge segment. The
first edge of a stationary walk is uniform. At each further step the
conditional chance of staying on remaining edges, avoiding a link
and avoiding all earlier vertices is at least
$\varepsilon-k/d\ge\varepsilon/2$. Thus the probability of an
acceptable walk from either starting side is at least
\[
                   \gamma=\tfrac12(\varepsilon/2)^{k-1}.
\]
This argument uses the remaining edges only to specify an event in
the original walk.

\paragraph{Joining the halves.}
Generate the $2k$-edge walk from its midpoint $v$. The two halves
are independent $k$-edge walks from $v$. Let $g(v)$ be the
conditional probability that a given one is acceptable.

Take $Q$ so large that every $k$-colouring of the pairs of a $Q$-set
has a monochromatic $p$-set. In any list of $Q$ acceptable walks
from $v$ there are two for which the vertices at equal positive
depths are never linked. Otherwise colour each pair by a witnessing
depth. A monochromatic $p$-set would give a clique in $R$, since a
link has distinct endpoints.

Sample $Q$ walks independently from the law conditional on
acceptance when $g(v)>0$. By symmetry and the union bound a specified pair
has the desired property with probability at least $1/\binom Q2$.
The unconditional probability of two acceptable halves with this
property is therefore at least
\[
              \frac{\E g(v)^2}{\binom Q2}
              \ge \frac{\gamma^2}{\binom Q2}.
\]
The depth-one condition deals with the two-edge segment at the
junction. Discarding nonsimple walks costs $O(1/d)$.

\paragraph{Why the path survives.}
No segment of length $2\le j\le k+1$ belongs to $\mathcal B'_j$.
Otherwise Lemma~\ref{lem:stretch} with $l=1$ would give linked
endpoints on a two-edge segment. A segment of length $j>k+1$
reaches at least $j-k$ edges into each half. If it belonged to
$\mathcal B'_j$, the same lemma with $l=j-k$ would give a link
at equal depths on the two halves. This is the reason to test all
depths at the midpoint.

By~\eqref{eq:discard}, only another $O(1/d)$ of the probability can
be lost. Hence a positive fraction of the original walks are retained
paths. Each ordered pair of endpoints in $M$ has retained weight
less than $H_L$. It follows that
\[
            E a^{k-1}b^k=O(m^2),\qquad
            E_0^{2k}=O(m^{k+1}n^k).
\]
This gives the first theorem above the linear threshold.
\end{proof}

\section{When the branch graph is bipartite}\label{sec:bip}

For Theorem~\ref{thm:inc} the branch graph is itself bipartite.
This gives us more information than the absence of a clique in $R$.
We use it to retain almost all paths, a fact that will be useful
when many paths must be chosen at once.

\begin{lemma}\label{lem:diffuse}
If $R$ contains no $K_{u,v}$ for fixed $u,v$, the endpoints of
any stationary walk of fixed length at least two are linked with
probability $o(1)$ as $d\to\infty$.
\end{lemma}

\begin{proof}
Condition on the vertex after the first step. The two endpoints are
independent, and each endpoint distribution has all atoms at most
$1/d$, by considering its last step from the conditioning vertex
outwards.

For these two distributions let $c$ be the link probability.
Draw $u$ samples from the first and $v$ from the second, all
independently. The probability that all cross pairs are linked is
at least $c^{uv}$. Indeed the expected second-side mass of the
common neighbourhood of the first $u$ samples is at least $c^u$
by convexity. Raising the mass to the power $v$ and averaging gives
the claim. Some two samples must coincide for this event to occur,
which has probability at most $\binom{u+v}2/d$. This bounds $c$
uniformly in the conditioning vertex.
\end{proof}

Assume henceforth that $G$ contains no $\Inc(\mathcal H)^{(L)}$.
We may discard isolated points of $\mathcal H$, since a copy in
the minimum degree regime leaves enough vertices for them. Take $h$
larger than the entire number of vertices in this subdivision.
The same greedy argument as in Section~\ref{sec:multi} shows that $R$
contains no copy of $\Inc(\mathcal H)$, hence no complete bipartite
graph large enough to contain it.

For every $2\le j\le L$, Lemma~\ref{lem:stretch} applied to a
fixed segment of length $2\max(1,j-k)$ in a path from
$\mathcal B'_j$ gives a link. Lemma~\ref{lem:diffuse} bounds the
probability of this link by $o(1)$. Together with~\eqref{eq:discard}
this proves that, in a branching random walk on any fixed tree,
with probability $1-o(1)$ the map is a copy and every path of
length at most $L$ is retained.

\section{Several paths from one point}\label{sec:spider}

An $s$-legged spider is a tree made of $s$ paths starting at one
centre and otherwise disjoint. For $s=2$ we mark the centre of the
resulting path. Let $T$ be the spider with every leg of length $L$,
centre and all leaves in $M$. We seek many copies of $T$ with a
bound on the weight of those with the same $s$ leaves. This will
replace the count of endpoint pairs by a count of $s$-tuples.

\subsection{Which part of a spider can be heavy?}

Start with the copies of $T$ in which every path of length at most
$L$ is retained. For $\boldsymbol\ell=(\ell_1,\ldots,\ell_s)$
with $1\le\ell_i\le L$, let $T_{\boldsymbol\ell}$ be the subtree
consisting of the first $\ell_i$ edges of each leg. Process these
subtrees in increasing order of their number of edges, breaking
ties arbitrarily. At each step take the distinct restrictions to
$T_{\boldsymbol\ell}$ of the copies still present. Let
$\mathcal F_{\boldsymbol\ell}$ be the union of the heavy leaf
classes in this projection, using $w_{T_{\boldsymbol\ell}}$.
Discard every full copy giving such a restriction. Once a subtree
has been processed, its remaining classes stay light.

Suppose two legs have $\ell_i+\ell_j\le L$. For fixed leaves,
use these two legs as a single path, then attach all the other
legs at its centre. Each path has fixed endpoints once the first
path is chosen. The weight is at most the product of the path weights,
since the extra factor at the centre is $\rho^{s-2}\le1$.
Thus the class has weight less than
\[
 H_{\ell_i+\ell_j}\prod_{\nu\ne i,j} H_{\ell_\nu}
 \le H_{\ell_1+\cdots+\ell_s}.
\]
This includes $s=2$. Hence $\mathcal F_{\boldsymbol\ell}$ is empty
unless every pair of lengths sums to more than $L$.

In the remaining case the family is admissible. Splitting at the
centre gives retained paths. Splitting inside one leg gives a
retained path and a shorter spider already processed. By
Lemma~\ref{lem:robust} we have a robust subfamily
$\mathcal F'_{\boldsymbol\ell}$ with loss of probability $O(1/d)$
on the subtree. By~\eqref{eq:proj} this also bounds the cost of this
loss on $T$.

\subsection{Choosing the branch vertices}

The internal vertices of a new spider must be fresh, but some of
its leaves may have been chosen much earlier. The following
flexibility in the positions of those leaves is useful.

\begin{lemma}\label{lem:targets}
Consider a member of $\mathcal F'_{\boldsymbol\ell}$. On leg $i$
mark the vertex at an even distance $d_i$ from the centre, where
\[
                \max(0,2\ell_i-L)\le d_i\le\ell_i .
\]
There are $h$ spiders with all legs of length $L$ having the marked
vertices as their leaves and disjoint outside those leaves.
\end{lemma}

\begin{proof}
At most one $d_i$ can be zero since $\ell_i+\ell_j>L$ for $i\ne j$.
The marks are therefore distinct. Let $W$ be a bounded set disjoint
from them. Fix the connected subtree from the centre up to the marks
and extend it within the family, choosing new vertices outside $W$.
For each leg keep the resulting outer path from its mark to its leaf,
of length $\ell_i-d_i$. These paths are mutually disjoint, even if
one starts at the original centre.

Move the leaves in turn along fresh paths of lengths
$L-2\ell_i+d_i$, keeping all other current leaves fixed. Each of
these lengths is even and nonnegative. Let $U$ consist of the marks and the vertices of the retained
and growing paths, including their current tips. At every step
$|U|\le\sum_i(1+L-\ell_i)\le sL$. Use $W\cup U$ as the
forbidden set for the new vertices.
Finally choose a member with the resulting leaf vector whose
interior avoids the same sets. This is possible by robustness. Its
leg $i$ extends to the mark by the two paths kept on that leg. The
total length is
\[
          \ell_i+(L-2\ell_i+d_i)+(\ell_i-d_i)=L.
\]
The initial subtree up to the marks is discarded. In particular it
does not matter whether its unmarked vertices were in $W$. Repeating
with the previous interiors added to $W$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inc}]
It remains to find a positive proportion of copies surviving all
the spider deletions. From a common centre take $Q$ independent
walks of length $L$, where $Q$ is a sufficiently large constant.
Keep their order. For any $s$ of the walks in increasing order, colour
the $s$-set by a vector $\boldsymbol\ell$ if the corresponding
initial legs form a member of $\mathcal F'_{\boldsymbol\ell}$. Use
any witnessing vector if there is a choice. Leave the $s$-set
uncoloured if no such vector exists.

Suppose the walks are simple and disjoint outside their centre.
If all $s$-sets were coloured, the finite hypergraph Ramsey theorem
would give $2|V(\mathcal H)|+1$ walks in their original order with
a common colour on all $s$-sets. We use only $L^s$ possible colours,
so $Q$ can be fixed before the degree threshold. We show that these
walks would give a forbidden copy.

First suppose that the points of $\mathcal H$ admit the partition
in the theorem. Apart from isolated points, the class containing the
apex is a singleton. Assign the classes to the $s$ positions of
$\boldsymbol\ell$. If a length is one, give its position to the apex.
There is at most one such length. Choose an even positive distance
$d_i=2\lfloor\ell_i/2\rfloor$ in every other position, and use the
same rule for the apex, giving distance zero when its length is one.
These distances satisfy Lemma~\ref{lem:targets}, since an odd
$\ell_i$ is at most $L-1$.

Assign a separate walk to each point, taking the classes in
consecutive blocks in their assigned order. Represent a point of
class $i$ by the vertex at distance $d_i$ on its walk. These
vertices are distinct, and every edge selects one walk from each
block. Lemma~\ref{lem:targets} therefore applies to every edge with
the same representatives for shared points.

Now let $L=2$ and allow any hypergraph with an apex. If all lengths
are two, represent all points at distance two on separate walks.
Otherwise precisely one length is one, say in position $i$. Use the
common centre for the apex. Number the walks in the homogeneous list
starting at one. Represent the other points at distance two on
distinct even-indexed walks. For an edge with chosen indices
$2r_1<\cdots<2r_{s-1}$, insert the walk with index $2r_1-1$
if $i=1$, or $2r_{i-1}+1$ if $i>1$. This puts an unused walk
in position $i$, even when $i=s$.
The mark on this walk is the common centre. The walk may change
from edge to edge since the marked vertex stays the same.

In each case, for every edge occurrence take one spider from
Lemma~\ref{lem:targets} whose interior avoids all point
representatives and all interiors chosen earlier. The representatives
and earlier interiors together use fewer than $h$ vertices by our
choice of $h$. Each vertex outside the current leaf set rules out at
most one candidate spider. The spider centres represent
the edge occurrences, so the resulting copy is
$\Inc(\mathcal H)^{(L)}$, a contradiction.

The constants $h$ and $Q$ depend only on $\mathcal H$ and $L$.
Choose $\eta$ next, then the lower threshold for $d$.
For the given host, fix all the deletions and extractions before
sampling. The discarded families
$\mathcal L_{\boldsymbol\ell}=\mathcal F_{\boldsymbol\ell}
\setminus\mathcal F'_{\boldsymbol\ell}$ are now fixed.

Choose the centre at random in $M$ with probability $D(v)/E$.
With probability $1-O(1/d)$ the $Q$ walks form an injective spider.
At least one $s$-set is then uncoloured. Each fixed increasing
$s$-tuple has the same law as the ordered legs of $T$. By the union
bound the random map on $T$ therefore avoids all the
robust families with probability at least
$(1-O(1/d))/\binom Qs$. The initial exclusions in
Section~\ref{sec:bip} cost $o(1)$. By~\eqref{eq:proj}, a restriction
falls in any one $\mathcal L_{\boldsymbol\ell}$ with probability
$O(1/d)$. There are only finitely many vectors, so excluding
all these events still leaves a positive proportion. Every
remaining uncoloured tuple survives. At a first deletion its prefix would belong to
$\mathcal F_{\boldsymbol\ell}$ and, as the extraction losses are
excluded, to $\mathcal F'_{\boldsymbol\ell}$. This would give it a
colour. Thus a fixed positive proportion survives.

The final vector $(L,\ldots,L)$ was itself processed, so each
surviving class on the $s$ leaves has weight below $H_{Ls}$.
There are at most $m^s$ such classes. Since $T$ has $ks+1$ vertices
assigned to $M$ and $ks$ to $N$, we obtain
\[
                Ea^{ks-1}b^{ks}=O(m^s),\qquad
                E_0^{2ks}=O(m^{ks+s-1}n^{ks}).
\]
Taking roots and including the linear regime proves the theorem.
\end{proof}

\paragraph{Odd lengths.}
The question in \cite[Section~6.2]{JL} remains open.
Two steps use parity. The endpoints of a two-edge segment, like
the ends of two walks of equal length from a common centre, lie
on the same side. An odd-length path cannot link them. Also, in
Lemma~\ref{lem:targets}, the required move has length
$L-2\ell_i+d_i$. For odd $L$ and a mark at the centre ($d_i=0$)
this is odd, beyond the reach of our two-edge moves.

\paragraph{Use of AI.}
AI assisted with the research, proofs, exposition and verification.

\end{document}